\documentclass{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Sharp entropy bounds for fermionic reduced density matrices},
  pdfauthor={Wren Aquila}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Bin}{Bin}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cN}{\mathcal N}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\fall}[2]{#1^{\underline{#2}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\newcommand{\zenodo}[1]{\href{https://zenodo.org/records/#1}{Zenodo~#1}}
\allowdisplaybreaks[1]

\begin{document}

\title[Entropy of fermionic reduced density matrices]{Sharp entropy bounds for fermionic\\ reduced density matrices}
\author{Wren Aquila}
\date{December 2026}

\begin{abstract}
Let $\rho_k$ be the trace-one reduction of an $n$-fermion state to $k$
particle slots. We prove that
$S(\rho_k)-\log\binom nk\ge (1-n\Tr\rho_1^2)/10240$
whenever $\min(k,n-k)$ exceeds an absolute constant, uniformly in the
one-particle space. The proof bounds averages of the purities over nearby
cuts and uses concavity of the entropy in the number of slots. Near a
Slater determinant the width of the average depends on the one-body
density matrix. We also prove $\binom nk\Tr\rho_k^2\le1$ when the smaller
side $b$ of the cut satisfies $b\le9$ or $n-b\ge4096b^5$. Consequently
the von Neumann entropy bound in Reuvers' Conjecture 5.10 holds at every
proper cut for all sufficiently large $n$, with equality precisely for
Slater determinants. The particle threshold is effective but
astronomically large.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $H$ be a separable complex Hilbert space, possibly finite-dimensional.
We normalize the exterior product so a wedge of orthonormal vectors
has norm one. For $n\ge2$ and a state $\rho$ supported on
$\bigwedge^n H\subset H^{\otimes n}$ write
\[
 \rho_j=\Tr_{j+1,\ldots,n}\rho,\qquad
 S_j=S(\rho_j)=-\Tr(\rho_j\log\rho_j),\qquad
 f_j=\binom nj\Tr\rho_j^2 .
\]
States are positive operators of trace one. We take $\rho_0=1$, use
natural logarithms and allow infinite entropy, with $0\log0=0$.
A proper cut separates $1\le k<n$ particle slots from the rest.
For a Slater determinant with occupied space $E$, $\rho_j$ is the
normalized projection onto $\bigwedge^j E$, so $S_j=\log\binom nj$
and $f_j=1$.

Reuvers \cite[Conjecture 5.10, (5.13)]{Reuvers} conjectured that such a
determinant minimizes both the von Neumann entropy and the R\'enyi entropy
of order two at every cut of a pure state. For pure and mixed states alike we
use the one-body deficit
\begin{equation}\label{def:Z}
 \Gamma_j=\binom nj\rho_j,\qquad
 \Delta=\Tr\bigl(\Gamma_1(I-\Gamma_1)\bigr),\qquad
 Z=\frac{\Delta}{n}=1-n\Tr\rho_1^2 .
\end{equation}

\begin{theorem}\label{thm:entropy}
There is an effective absolute integer $k_0\ge 11$ such that for every
$n$, every state on $\bigwedge^n H$ and every cut with
$\min(k,n-k)\ge k_0$,
\begin{equation}\label{eq:main}
 S_k-\log\binom nk\ \ge\ \frac{Z}{10240}.
\end{equation}
Equality holds precisely for pure Slater determinants.
\end{theorem}

\begin{corollary}\label{cor:all}
Put $n_0=(k_0-1)+4096(k_0-1)^5$. For every $n\ge n_0$ and every
proper cut,
\[
 S_k\ge\log\binom nk ,
\]
with equality precisely for pure Slater determinants.
\end{corollary}

Theorem~\ref{thm:entropy} applies in particular to a balanced cut.
The cutoff furnished by the proof is astronomically large. We explain
the scale of the losses in Section~\ref{sec:averaging}. The next result
supplies the small cuts needed for the corollary.

\begin{theorem}\label{thm:purity}
For every proper cut with $b=\min(k,n-k)$ satisfying
\[
 b\le9 \qquad\text{or}\qquad n-b\ge4096 b^5
\]
one has
\begin{equation}\label{eq:purity}
 f_k\le1,\qquad S_k\ge\log\binom nk .
\end{equation}
Equality in either inequality characterizes pure Slater determinants.
Moreover, for a pure state, if $b\ge2$ and $n\ge2(b+4096b^5)$, then
\begin{equation}\label{eq:fixedstab}
 1-f_k\ \ge\ \frac{Z}{132 b^2}.
\end{equation}
\end{theorem}

The proof of \eqref{eq:purity} uses the ancillary files only for
$4\le b\le9$ with $n-b<4096b^5$. The certificates for these six
cuts are in \texttt{anc/cut4.json} through \texttt{anc/cut9.json},
respectively. Section~\ref{sub:cert} prints all the data for $b=2,3$.
Theorem~\ref{thm:entropy}, Corollary~\ref{cor:all} and the stability
bound \eqref{eq:fixedstab} require no ancillary files.

\begin{proof}[Proof of Corollary~\ref{cor:all} from the two theorems]
Put $b=\min(k,n-k)$. For $b=1$ use the one-body bound and
complementation as in Section~\ref{sec:prelim}. For every
$2\le b<k_0$ we have $n\ge n_0\ge b+4096b^5$ by monotonicity.
Thus Section~\ref{sec:interval} gives \eqref{eq:purity} throughout
this range. For $b\ge k_0$ apply Theorem~\ref{thm:entropy} and the
characterization of $Z=0$ in Section~\ref{sec:prelim}.
\end{proof}

\subsection*{Relation to previous work}
Reuvers \cite[Conjecture 5.10]{Reuvers} credits three antecedents.
Haque, Zozulya and Schoutens \cite[(2)]{HZS} stated the von Neumann
entropy bound, and Lemm \cite[Remark 2.8(ii)]{LemmFirst} conjectured
it for fixed $k>2$ in his first version. Carlen, Lieb and Reuvers
\cite[Conjectures 2.4 and 2.5]{CLR} posed the two-body problem.
For purity we follow their formulation as a maximization of the
Hilbert--Schmidt norm in the text preceding Conjecture 2.5,
equivalently the direction in \cite[(5.14)]{Reuvers}.

Goel \cite[Section 2.1, Proposition 2.1]{Goel} identifies a gap in
the passage from (A15) to (A16) in Majtey et al.~\cite[Appendix A]{Majtey}.
In his example no orbital basis induces an eigenbasis of the
marginal on the exterior power, as that step would require.

Christiansen \cite[Theorem 1]{Christiansen} proved
$\norm{\Gamma_2}_{\HS}=O(n)$.
Visconti \cite[Theorem 1]{Visconti} extended this estimate to
$\norm{\Gamma_k}_{\HS}\le C_k n^{k/2}$ for fixed $k$.

A research card of Z.~He \cite{He} (1 December 2026) announces an
exact spectral formula for the $k$-body purity $\norm{\Gamma_k}_{\HS}^2$
through two-copy particle rotations and Bernstein coefficients. It also
announces, for $n\ge9$ (his $N$ is our $n$), the bound $f_k\le1$ at
every cut for pure states supported on $\bigwedge^n E$ with $E\subset H$
of dimension at most $n+5$, as a result awaiting independent
confirmation. No written proof was available to us, and our argument
was found independently.

The sharp two-body bound $f_2\le1$ for $n\ge3$ is due to Fei
\cite[Theorem 1.1]{Fei} (12 December 2026) and Goel
\cite[Theorem 1.1]{Goel} (13 December 2026). We give a short proof
because the second moment in our entropy argument uses this result.
Goel's first version of 13 December already contains Theorems~1.3--1.5
and Open Questions~7.1--7.3 \cite{Goel}. Those theorems cover every
cut for $n\le7$, the three-body case for $n\ge1000$ and each fixed
cut for sufficiently many particles. The threshold and stability
constant in his Theorem~1.5 are non-explicit.

Theorem~\ref{thm:purity} covers every cut for $n\le19$. It also gives
\eqref{eq:purity} at $k=3$ for all $n\ge6$, settling the first part
of Goel's Question~7.1 on the interval $8\le n\le999$.
Section~\ref{sec:stability} answers the second part, which asks for
explicit constants in his Theorem~1.5 for $k\ge4$.

The polynomial condition in Theorem~\ref{thm:purity} allows some growth
of $b$. The purity half of the conjecture for general growing cuts,
in particular $b$ proportional to $n$ as in
\cite[Open Question 7.2]{Goel}, remains open. For the von Neumann
entropy the range left by our results consists of finitely many pairs
$(n,b)$ with $10\le b<k_0$ and $n-b<4096b^5$.

\subsection*{Outline}
A binomial average of the $f_j$ is a convex combination of Legendre
polynomials. We derive this representation from the two-copy transfer
of Semenyakin, Cheipesh and Herasymenko \cite{SCH} and the
$\mathfrak{su}(2)$ transfer moments of Goel \cite[Section 5]{Goel}.
A binomial average at mean $k\le n/2$ has variance of order $k$.
At that scale the curvature of $\log\binom nk$ can absorb the entire
gain from the purity estimate. We raise the degree of the polynomial
in the Bernstein basis to obtain an average with variance of order
$k^{2/3}$. Lemm's concavity inequality for pure states
\cite[Theorem 1.1(ii)]{Lemm} and subadditivity then let us pass to
a single entropy at a cost tending to zero.

There is a further difficulty when $Z$ tends to zero. We separate off
the part of the state with many particles outside the first $n$
natural orbitals. Only the tensor square of this part escapes an
improved transfer estimate. Its contribution involves the purity of
one fixed auxiliary state with a coefficient of order $Z^2$. This
permits a second average of radius proportional to $Z k^{1/3}$.

Sections~\ref{sec:prelim} and \ref{sec:averaging} give the reductions
and prove the entropy theorem from two estimates.
Sections~\ref{sec:transfer}--\ref{sec:excitations} prove those estimates.
The purity argument in Sections~\ref{sec:table}--\ref{sec:stability}
uses a symmetric array of contractions of three copies. Only its
two-body calculation enters Theorem~\ref{thm:entropy}, through
Lemma~\ref{lem:gap}.

\section{Reductions and entropy inequalities}\label{sec:prelim}

For a unit orbital $e$, the sum over the $n$ slots of the projections
onto $e$ is a projection on $\bigwedge^n H$. Indeed, in a determinant
basis built from an orbital basis containing $e$, it counts the
occurrences of $e$.
Its expectation is $\av{e,\Gamma_1 e}$. Thus $0\le\Gamma_1\le I$,
$0\le Z\le1$, and $Z=0$ forces $\Gamma_1$ to be a rank $n$ projection.
In that case the number outside its range has expectation zero and
the state is supported on the one-dimensional top exterior power of
the range. This proves the assertion about $Z$ and gives $f_1\le1$.
Expanding a determinant across a cut gives one Schmidt term for each
subset of the occupied orbitals of the prescribed size, all with the
same absolute coefficient. Thus determinants attain all the stated bounds.

For a pure state, which we also denote by its unit vector $\psi$, the
Schmidt decomposition gives $S_j=S_{n-j}$ and $f_j=f_{n-j}$. Moreover,
by Jensen's inequality with the eigenvalues of $\rho_j$ as weights,
\begin{equation}\label{eq:jensen}
 S_j\ge-\log\Tr\rho_j^2
 =\log\binom nj-\log f_j\ge\log\binom nj+1-f_j.
\end{equation}
This holds also for mixtures and for infinite entropy. We shall use
$P_j=\Tr\Gamma_j^2=\binom nj f_j$.

\subsection{Entropy on particle slots}
We recall strong subadditivity in finite dimension
\cite{LR},
\begin{equation}\label{eq:ssa}
 S(AB)+S(BC)\ge S(B)+S(ABC),
\end{equation}
where each term is the entropy of the indicated marginal. We include a derivation. For positive definite
density matrices $R,Q$ on a tensor product, write $R',Q'$ for their
partial traces over the last factor. On the Hilbert spaces of matrices
with the Hilbert--Schmidt inner product, put
\[
 \mathcal D X=QXR^{-1},\qquad
 \mathcal D' X=Q'X(R')^{-1},\qquad
 V X=(X(R')^{-1/2}\otimes I)R^{1/2}.
\]
Directly from the partial trace, $V^*V=I$ and
$V^*\mathcal D V=\mathcal D'$. For $Y>0$ one has
$(V^*YV)^{-1}\le V^*Y^{-1}V$ by restricting the supremum in
\[
 \av{u,Y^{-1}u}=\sup_v(2\operatorname{Re}\av{u,v}-\av{v,Yv})
\]
to the range of $V$ for $u$ in that range. Apply this to
$Y=\mathcal D+sI$ and integrate using
$-\log x=\int_0^\infty((x+s)^{-1}-(1+s)^{-1})\,ds$.
Thus $-\log\mathcal D'\le V^*(-\log\mathcal D)V$.
Taking the quadratic form at $(R')^{1/2}$ gives
\[
 \Tr R'(\log R'-\log Q')\le \Tr R(\log R-\log Q),
\]
since $V(R')^{1/2}=R^{1/2}$ and left and right multiplication commute.
Take $R$ on $ABC$, $Q=R_A\otimes R_{BC}$ and trace out $C$.
Expansion gives \eqref{eq:ssa}, which extends by continuity to singular
states.

For a permutation-invariant state all sets of $j$ slots have equal
entropy. Applying \eqref{eq:ssa} to two such sets with $j-1$ common
slots gives
\[
 2S_j\ge S_{j-1}+S_{j+1}\qquad(1\le j<n).
\]
For permutation-invariant pure states and $2\le j<n$ this recovers
Lemm's concavity inequality \cite[Theorem 1.1(ii)]{Lemm}. The argument here also
applies to mixtures. At $j=1$ the common system is empty and the
inequality is ordinary subadditivity, with $S_0=0$. By piecewise
linear interpolation, $S_k\ge\E S_J$ for any random variable $J$
on $\{0,\ldots,n\}$ of mean $k$.

\begin{lemma}\label{lem:curvature}
If $1\le k\le n/2$ and $\E J=k$, then in finite dimension
\begin{equation}\label{eq:curvature}
 S_k-\log\binom nk\ge1-\E f_J-8\Var(J)/k .
\end{equation}
\end{lemma}
\begin{proof}
For integers $m\ge1$ and $h\ge-m$,
\[
 \log (m+h)!-\log m!-h\log m\le 4h^2/m .
\]
For $h>0$ sum $\log(1+r/m)\le r/m$ from $1$ to $h$.
For $h<0$ use the upper bound $\int_{m+h}^m\log(m/x)\,dx$.
If $|h|\le m/2$ the integrand is at most $2(m-x)/m$.
Otherwise the integral is at most $m\le4h^2/m$.
Apply the bound to $m=k,n-k$ with shifts $J-k,k-J$ respectively.
The linear terms vanish in expectation. Now use concavity and
\eqref{eq:jensen}.
\end{proof}

\subsection{Mixtures and limits}\label{sub:limits}
It suffices to prove \eqref{eq:main} for finite-dimensional pure
states with a coefficient strictly larger than $1/10240$.
Indeed for a finite ensemble with weights $p_\nu$ write
$\bar\rho_j=\sum_\nu p_\nu\rho_{j,\nu}$. Apply \eqref{eq:ssa} with
$A$ a classical register holding $\nu$, $B$ one slot and $C$ the
other $k-1$ slots. The entropy of a block diagonal state with blocks
$p_\nu\rho_{j,\nu}$ is the entropy of the weights plus the mean of
the block entropies $S(\rho_{j,\nu})$. It follows that
\begin{align}
 S(\bar\rho_k)-\sum_\nu p_\nu S(\rho_{k,\nu})
 &\ge S(\bar\rho_1)-\sum_\nu p_\nu S(\rho_{1,\nu})\notag\\
 &\ge \tfrac12\left(Z(\bar\rho)-\sum_\nu p_\nu Z(\rho_\nu)\right).
 \label{eq:mix}
\end{align}
For the second inequality use concavity of
$g(x)=-x\log x+nx^2/2$ on $[0,1/n]$. Its trace is concave on
matrices with spectrum there, by applying scalar Jensen in an
eigenbasis of the average and then to the spectral measure of each
summand. The parenthesis in \eqref{eq:mix} is nonnegative by
convexity of squared norm. Hence any pure coefficient at most $1/2$
passes to mixtures with their own $Z$.

For the passage to separable $H$, purify the state on
$\bigwedge^n H\otimes\cR$ by adjoining a separable reference space.
Project onto increasing finite-dimensional subspaces exhausting $H$
in every slot, using the same projection in all slots, and similarly
in $\cR$. Normalize the projected vector and trace out the reference.
The resulting states converge in trace norm, as do their marginals.
In particular $Z$ and all purities converge.

At a cut of finite entropy the Schmidt matrix of the unnormalized
projected purification, with the reference on the far side, is a
two-sided compression. It converges in Hilbert--Schmidt norm and its
ordered singular values are bounded termwise by the original ones,
by the min--max principle. Thus the ordered eigenvalues of the
normalized marginal converge termwise and are eventually bounded by
twice the corresponding original eigenvalues $x_l$. For
$x_l\le1/(2e)$ the entropy terms are then at most $-2x_l\log x_l$.
Dominated convergence gives convergence of entropies. Infinite
entropy needs no approximation for a lower bound. This proves the
reduction for \eqref{eq:main}, including strictness for $Z>0$ if
there is a fixed margin in the coefficient.

For \eqref{eq:purity} with $b=1$, the one-body bound and
complementation at the start of Section~\ref{sec:prelim} give the
pure-state result including equality. For $b\ge2$,
Section~\ref{sub:criterion} gives a sufficient condition for
pure-state uniqueness on separable spaces. Sections~\ref{sub:cert}
and \ref{sec:interval} establish the bound and force this condition
at equality in their respective ranges. Convexity of squared
Hilbert--Schmidt norm on a spectral ensemble then gives the purity
bound for mixtures. Equality forces equality for every component
of positive weight and identical $k$-body marginals, by the variance
identity for squared norm. The determinants must have the same
one-body marginal and hence the same occupied space, so represent
one ray. By \eqref{eq:jensen} equality in the entropy bound also
requires purity equality.

\section{From purity averages to entropy}\label{sec:averaging}

Until Section~\ref{sec:table} we work with a finite-dimensional pure
state. We take $k\le n/2$ by complementation. The notation $\lesssim$
and $O(\cdot)$ uses effective absolute constants throughout, and
$\asymp$ denotes bounds in both directions. The following propositions
separate the two scales of averaging.

\begin{proposition}\label{prop:average}
There are absolute constants $C_1,C_2\ge1$ with the following properties.
For each real $a\ge2$ and all $k$ sufficiently large in terms of $a$,
uniformly for $n\ge2k$, there is a law on $\{0,\ldots,n\}$ depending
only on $a,n,k$ such that
\begin{equation}\label{eq:mean}
 \E J=k,\qquad \Var(J)\le4a k^{2/3},\qquad
 \E f_J\le 1-Z/1280+C_1 a^{-3/4}.
\end{equation}
Also, for every sufficiently large $k$ and every unit vector,
\begin{equation}\label{eq:window}
 \sum_{|j-k|\le k^{1/3}} f_j \le C_2 k^{1/3}.
\end{equation}
\end{proposition}

\begin{proposition}\label{prop:point}
Put $c_0=1/2560$. There are an absolute constant $C_4$ and an absolute
integer $b_*$ such that for each $\psi$ there is a unit vector
$\chi\in\bigwedge^n H$ for which
\begin{equation}\label{eq:point}
 f_j(\psi)\le 1-c_0Z+C_4 Z^2(1+f_j(\chi))
 \qquad\bigl(\min(j,n-j)\ge b_*\bigr).
\end{equation}
In particular the same $\chi$ works throughout any window of cuts.
\end{proposition}

We prove Proposition~\ref{prop:average} in Section~\ref{sec:hyper}
and Proposition~\ref{prop:point} in Section~\ref{sec:excitations}.
When $Z$ is bounded below, a fixed $a$ makes the error in
\eqref{eq:mean} smaller than $Z/2560$. In \eqref{eq:point} the error can be large at a
single cut, but \eqref{eq:window} controls its sum.

\begin{proof}[Proof of Theorem~\ref{thm:entropy} given the propositions]
We may take $C_4\ge10^{16}$, in view of the factor $\eps^{-2}$ in
Section~\ref{sec:excitations}. Fix
\[
 B=\max(1,4C_4 C_2/c_0),\qquad z_0=\min(1/B,c_0/(4C_4)).
\]
For $0<Z\le z_0$ take $J$ uniform on the integers from $k-h$ to $k+h$,
where
\[
 h=\lfloor BZ k^{1/3}\rfloor .
\]
This includes $h=0$. We have $h\le k^{1/3}$, so all smaller sides
are at least $k-k^{1/3}$, even when the window crosses the midpoint.
For sufficiently large $k$, apply \eqref{eq:point} and then
\eqref{eq:window} to $\chi$. Since $2h+1\ge BZ k^{1/3}$,
\[
 \E f_J\le 1-c_0Z+C_4 Z^2+(C_4 C_2/B)Z
 \le 1-c_0Z/2 .
\]
The curvature cost in \eqref{eq:curvature} is at most
$8B^2 Z^2 k^{-1/3}$. Choose $k$ large enough that
$8B^2 z_0 k^{-1/3}\le c_0/8$. This leaves a gain of $3c_0Z/8$.

For $Z\ge z_0$ choose $a\ge2$ so that
$C_1 a^{-3/4}\le z_0/5120$, then take $k$ large enough for
\eqref{eq:mean} and
\begin{equation}\label{eq:cutoff}
 32a k^{-1/3}\le z_0/5120 .
\end{equation}
Equations \eqref{eq:curvature} and \eqref{eq:mean} give a gain of
at least $Z/2560$. All choices are absolute and independent of the
orbital dimension. In both ranges the coefficient exceeds $1/10240$.
Now use Section~\ref{sub:limits} and the characterization of $Z=0$.
\end{proof}

\subsection*{Size of the cutoff}
These prescriptions give an effective $k_0$ by taking the maximum of
the sufficient thresholds. They already require $z_0\le10^{-20}$ and
$a\ge(5120/z_0)^{4/3}>4\cdot10^{31}$. Thus \eqref{eq:cutoff} alone
puts the sufficient cutoff chosen this way above $10^{170}$.
This illustrates the cost of the parameter choices. We have not evaluated an upper bound for $k_0$. The smallest
cutoff for which \eqref{eq:main} holds could be much smaller.

\section{Two-copy transfer and the purity polynomial}\label{sec:transfer}

We use ordinary tensor products of two fermionic Fock spaces. Within
one copy let $a_l^\dagger$ act by exterior multiplication by the
$l$th basis orbital and let $a_l$ be its adjoint. They satisfy
\[
 a_l a_m^\dagger+a_m^\dagger a_l=\delta_{lm}I,\qquad
 a_l a_m+a_m a_l=0 .
\]
For an increasing set $I$ use the increasing product $a_I^\dagger$
and let $a_I$ be its adjoint. In the orthonormal determinant basis
\begin{equation}\label{eq:entries}
 (\Gamma_j)_{A,B}=\av{a_B^\dagger a_A}_\psi,\qquad |A|=|B|=j .
\end{equation}
Indeed, splitting each determinant after $j$ slots gives coefficient
$\binom nj^{-1/2}$ times the shuffle sign for each choice of $j$
orbitals. Multiplying the marginal by $\binom nj$ therefore gives the
Gram entries $\av{a_B\psi,a_A\psi}$.

Set
\[
 T=\sum_l a_l^\dagger\otimes a_l,\qquad
 K=T^\dagger T,\qquad T^{[r]}=T^r/r!,\qquad \Phi=\psi\otimes\psi .
\]
Up to exchange of copies $T$ is the operator in
\cite[(2)--(3), (8)--(9)]{SCH}. The squared divided-power norms on
$\Phi$ are the twisted purities of that paper. We use the transfer
moment calculation of \cite[Section 5, especially (5.1)]{Goel}.
We include the algebra in a form that will also apply to two
different groups of orbitals.

\begin{lemma}[Normal ordering]\label{lem:order}
Let $T_{\mathrm p}=\sum_l p_l^\dagger\otimes p_l$ use one group of fermionic
modes. On the sector with $v$ particles of this group in the second
copy,
\begin{equation}\label{eq:order}
 (T_{\mathrm p}^{[a]})^\dagger T_{\mathrm p}^{[a]}
 =\sum_{j=0}^a(-1)^j\binom{v-j}{a-j}
    \sum_{|A|=|B|=j}p_B^\dagger p_A\otimes p_A^\dagger p_B .
\end{equation}
Binomials with infeasible indices are zero, including negative tops.
Other modes may be present in both copies.
\end{lemma}
\begin{proof}
Distinct transfer summands commute by two anticommutations and
repeated ones vanish. Thus
$T_{\mathrm p}^{[a]}=(-1)^{\binom a2}\sum_{|I|=a}p_I^\dagger\otimes p_I$.
On squaring the norm the common sign disappears and the summands are
$p_I p_J^\dagger\otimes p_I^\dagger p_J$.

In normal ordering the first word, choose the contracted set
$U\subset I\cap J$ and write $I=U\sqcup A$, $J=U\sqcup B$, with
$|A|=|B|=j$. Its contribution is
\[
 (-1)^j\sgn(U,A)\sgn(U,B)\,p_B^\dagger p_A ,
\]
where the signs sort the concatenations into increasing order.
Indeed the shuffles give $p_A p_U p_U^\dagger p_B^\dagger$ up to
the two signs. The full contraction of $p_U p_U^\dagger$ is $1$.
Moving the $j$ remaining creators past the $j$ annihilators without
further contractions gives $(-1)^{j^2}=(-1)^j$. Each chosen set
has a unique matching of letters. The residual sets $A,B$ may intersect.
The same two shuffles turn the second word into
$p_U^\dagger p_A^\dagger p_B p_U$, canceling both shuffle signs.
Moving the $U$ words to the middle now costs $2j|U|$ crossings.

For fixed $A,B$ we can sum over all $U$ of size $a-j$ in
$p_A^\dagger p_U^\dagger p_U p_B$. Overlap with $A$ or $B$ gives
zero. The middle sum counts occupied subsets \emph{after} $p_B$
has acted, so its value is $\binom{v-j}{a-j}$. This proves
\eqref{eq:order}.
\end{proof}

\subsection{Spectral weights}
For a two-copy vector $\Psi$ of particle numbers $(n,n)$ let
$\Pi_i$ be the spectral projection of $K$ at
$\lambda_i=i(i+1)$ and set $w_i(\Psi)=\norm{\Pi_i\Psi}^2$.
Write $w_i=w_i(\Phi)$. The number operators $\cN_1,\cN_2$ satisfy
\[
 [T,T^\dagger]=\cN_1-\cN_2,\qquad
 [\cN_1-\cN_2,T]=2T
\]
by the anticommutation relations. Since
$[K,T]=-(\cN_1-\cN_2)T$, on equal initial numbers we obtain
\[
 KT^r=T^r(K-r(r+1)),\qquad
 (T^\dagger)^r T^r=\prod_{h=0}^{r-1}(K-h(h+1)).
\]
The product vanishes at $r=n+1$, so these projections for
$0\le i\le n$ exhaust the space. For $0\le r\le n$ put
\begin{equation}\label{eq:U}
 U_{ir}=\frac{\binom ir\binom{i+r}r}{2^r\binom nr},\qquad
 W_r(\Psi)=\frac{\norm{T^{[r]}\Psi}^2}{2^r\binom nr}
          =\sum_{i=0}^n w_i(\Psi) U_{ir}.
\end{equation}
The last equality follows by evaluating the product and dividing by
$(r!)^2$ before normalization. On the product vector use
\eqref{eq:order} with all modes and \eqref{eq:entries} to obtain
\[
 \norm{T^{[r]}\Phi}^2=\sum_{j=0}^r(-1)^j\binom{n-j}{r-j}P_j,\qquad
 W_r(\Phi)=2^{-r}\sum_{j=0}^r(-1)^j\binom rj f_j .
\]

Write $L_i$ for the Legendre polynomial normalized at $1$. We use
\begin{equation}\label{eq:legendre}
 L_i(1-2t)=\sum_{r=0}^i(-1)^r\binom ir\binom{i+r}r t^r
 =\sum_{r=0}^i(-1)^r\binom ir^2 t^r(1-t)^{i-r}.
\end{equation}
Both formulas follow by differentiating $t^i(1-t)^i$ exactly $i$
times and dividing by $i!$, using expansion or the product rule.
Comparing coefficients of $t^r$ by \eqref{eq:U} now gives
\begin{equation}\label{eq:F}
 F(t):=\sum_{j=0}^n\binom nj t^j(1-t)^{n-j}f_j
      =\sum_{i=0}^n w_i L_i(1-2t),\qquad \sum_i w_i=1 .
\end{equation}
Indeed the coefficient on either side is
$(-2)^r\binom nr W_r(\Phi)$.

\begin{lemma}\label{lem:gap}
On $[0,1]$ we have $0\le F(t)\le1$. For $0<t\le1/2$,
\begin{equation}\label{eq:gap}
 D(t):=1-F(t)\ge\frac{t\Delta}{64(1+4nt)}
 \ge\frac Z{320}\quad\text{if }nt\ge1 ,
\end{equation}
where the condition $nt\ge1$ applies only to the last inequality.
\end{lemma}
\begin{proof}
Put $p=L_i$, $\lambda=i(i+1)>0$. The equation
$((1-x^2)p')'=-\lambda p$, also immediate from
\eqref{eq:legendre}, gives
\[
 \mathcal E=p^2+(1-x^2)(p')^2/\lambda,\qquad
 \mathcal E'=2x(p')^2/\lambda .
\]
Thus $p^2\le \mathcal E\le1$ on $[0,1]$, and parity gives $|p|\le1$ on
$[-1,1]$. This and the nonnegative Bernstein expansion prove the first
claim. On $[0,1)$,
$p'(x)=\lambda\int_x^1p(y)\,dy/(1-x^2)$, so $|p'|\le\lambda$.
On the last $1/(4\lambda)$ of this interval, $p\ge3/4$,
$p'\ge3\lambda/8$ and $\mathcal E'\ge\lambda/8$. Hence
$1-p(x)\ge(1-\mathcal E(x))/2\ge(\lambda/16)\min(1-x,1/(4\lambda))$.
In particular, including $i=0$,
\begin{equation}\label{eq:scalar}
 1-L_i(1-2t)\ge\frac{t\lambda_i}{64(1+t\lambda_i)}
 \qquad(0\le t\le1/2).
\end{equation}

Under the probability weights $w_i$, the first two coefficients in
\eqref{eq:F} give
\[
 \E\lambda_i=\Delta,\qquad
 \E[\lambda_i(\lambda_i-2)]
 =4\binom n2(1-2 f_1+f_2)\le4(n-1)\Delta .
\]
Here $f_2\le1$ follows from the two-body calculation in
Section~\ref{sub:cert} for $n\ge4$, from complementation for $n=3$,
and from $f_n=1$ for $n=2$. Thus $\E\lambda_i^2\le4n\Delta$.
For $\Delta>0$ Cauchy--Schwarz gives
\[
 \E\frac{\lambda_i}{1+t\lambda_i}
 \ge\frac{(\E\lambda_i)^2}{\E\lambda_i+t\E\lambda_i^2}
 \ge\frac{\Delta}{1+4nt}.
\]
Combine with \eqref{eq:scalar}. The case $\Delta=0$ is immediate.
\end{proof}

\section{Coefficients and exponential moments}\label{sec:coeff}

For $N\ge n$ and $1\le l\le N/2$, put
\[
 t=l/N,\quad \sigma=\sqrt{t(1-t)},\qquad
 \phi(x)=\tfrac12\big((1+x)\log(1+x)+(1-x)\log(1-x)\big),
\]
\[
 A_i=n\phi(i/n),\qquad B_i=N\phi(i/N)\qquad (0\le i\le n).
\]
Integration of the power series for
$\phi'(x)=\frac12\log((1+x)/(1-x))$ shows that $\phi(x)/x^2$
increases from $1/2$ to $\log 2$ on $[0,1]$, using endpoint limits.
Thus
\begin{equation}\label{eq:phi}
 i^2/(2n)\le A_i\le i^2/n,\qquad B_i\le(n/N) A_i .
\end{equation}
Write $R_i(N,l)$ for the coefficient of $\binom Nl t^l(1-t)^{N-l}$
in the degree $N$ Bernstein expansion of $L_i(1-2t)$, where $t$
is the polynomial variable before evaluation. By \eqref{eq:legendre},
\begin{equation}\label{eq:R}
 R_i(N,l)=\frac{[z^l](1+z)^{N-i}
          \sum_{h=0}^i\binom ih^2(-z)^h}{\binom Nl}.
\end{equation}
The exponent $B_i$ will measure possible growth of this coefficient,
while $A_i$ measures decay of the spectral weights.

\begin{lemma}\label{lem:contour}
Uniformly in the above range,
\begin{align}
 |R_i(N,l)|&\lesssim \sqrt l\,e^{B_i},\label{eq:rough}\\
 |R_i(N,l)|&\lesssim (1+i\sigma)^{-1/2}e^{B_i}
                \qquad(i/N\le\sigma/2).\label{eq:fine}
\end{align}
For all sufficiently large $l$, when $i^2\le N$ we have
\begin{equation}\label{eq:low}
 |R_i(N,l)|\lesssim1,\qquad
 R_i(N,l)\le 1-\tfrac14(1-L_i(1-2t)).
\end{equation}
\end{lemma}

\begin{proof}
Write $\ii=\sqrt{-1}$. On $z=t e^{\ii\theta}/(1-t)$, $-\pi\le\theta\le\pi$,
Cauchy's formula for \eqref{eq:R} integrates
\[
 e^{-\ii l\theta}
 \left(\frac{1+z}{1+|z|}\right)^N
 L_i\left(\frac{1-z}{1+z}\right)
\]
against $d\theta/(2\pi)$ and divides by
$\binom Nl t^l(1-t)^{N-l}\gtrsim l^{-1/2}$ by Stirling's formula.
At $z=-1$ use polynomial continuation. Put
\[
 s=2\sigma|\sin(\theta/2)|,\qquad
 u=\frac{1+\ii\sqrt z}{1-\ii\sqrt z}.
\]
Rationalizing gives
\[
 \frac{u+u^{-1}}2=\frac{1-z}{1+z},\quad
 \max(|u|,|u|^{-1})=\sqrt{\frac{1+s}{1-s}},\quad
 v:=|\sin(\arg u)|=\frac{2\sigma|\cos(\theta/2)|}{\sqrt{1-s^2}}.
\]
We may invert $u$ so $|u|\ge1$. Factoring the generating function
$(1-2xy+y^2)^{-1/2}=\sum_{i\ge0}L_i(x)y^i$ at $x=(u+u^{-1})/2$
gives
\[
 L_i((u+u^{-1})/2)=\sum_{j=0}^i b_j b_{i-j}u^{i-2j},
 \qquad b_j=4^{-j}\binom{2j}j .
\]
The generating function itself follows by expanding at $x=1-2t$
in powers of $t$ and using \eqref{eq:legendre}.

The weights $b_j b_{i-j}$ sum to one. We claim the bound
$O(|u|^i(1+iv)^{-1/2})$, where $i$ denotes the polynomial index.
For $iv\le4$ this is immediate. Otherwise divide by $u^i$ and
remove $J=\lceil1/v\rceil$ terms at each end. Their combined
absolute contribution is $O(\sqrt{J/i})$ since
$b_j\lesssim(j+1)^{-1/2}$. In the middle the weights first decrease
and then increase, by $b_{j+1}/b_j=(2j+1)/(2j+2)$. Their maximum
and total variation are $O((Ji)^{-1/2})$, also after multiplication
by the decreasing factor $|u|^{-2j}\le1$. The phase ratio
$e^{-2\ii\arg u}$ has distance $2v$ from one, so each geometric
sum has modulus at most $1/v$. Summation by parts gives a middle
contribution $O(1/(v\sqrt{Ji}))$, proving the claim.

The modulus of $(1+z)/(1+|z|)$ is $\sqrt{1-s^2}$. Thus the
remaining exponential factor satisfies
\begin{equation}\label{eq:gauss}
 (1-s)^{(N-i)/2}(1+s)^{(N+i)/2}
 \le\exp\bigl(B_i-N(s-i/N)^2/8\bigr).
\end{equation}
Its logarithm is maximal at $s=i/N$ with value $B_i$, and has
second derivative at most $-N/4$ on $[0,1)$. This also proves the
bound for the endpoint maximum $i=N$. We obtain \eqref{eq:rough}.

When $i/N\le\sigma/2$, on $|\theta|\le2\pi/3$ we have $v\ge\sigma$
and $|d\theta/ds|\le2/\sigma$ on either half. The Gaussian integral
saves a factor $O(1/(\sigma\sqrt N))=O(l^{-1/2})$. Outside this arc
$s\ge\sqrt3\,\sigma$, so the contribution after removing $e^{B_i}$
is $O(\sqrt l\exp(-l/16))$ by \eqref{eq:gauss}. Since $i\sigma\le l$
in this range, \eqref{eq:fine} follows.

For $i^2\le N$ and $l\ge8$, $B_i\le1$ and $i/N\le\sigma/2$.
This proves the absolute bound in \eqref{eq:low}. Write
$X=t i(i+1)$. When $X$ exceeds a sufficiently large absolute constant
$X_0$, \eqref{eq:fine} and $i\sigma\ge\sqrt X/2$ imply
$|R_i(N,l)|\le1/2$, which suffices. For $X\le X_0$, use the
Bernstein coefficients of monomials to write
\[
 R_i(N,l)=\sum_{r=0}^i(-1)^r\binom ir\binom{i+r}r
                    \frac{\fall l r}{\fall N r},
\]
where $\fall l r=l(l-1)\cdots(l-r+1)$ with empty product one.
Indeed the coefficient of index $l$ for the monomial $t^r$ is
$\binom{N-r}{l-r}/\binom Nl$. The quotient of falling factorials
divided by $t^r$ belongs to $[0,1]$ and differs from one by at most
$r(r-1)/(2l)$, by bounding the loss in the numerator product alone.
This remains true for $r>l$. As
$\binom ir\binom{i+r}r\le[i(i+1)]^r/(r!)^2$,
\[
 |R_i(N,l)-L_i(1-2t)|
 \le\frac1{2l}\sum_{r\ge2}\frac{r(r-1)X^r}{(r!)^2}
 \le\frac{X^2 e^{X_0}}{2l} .
\]
Indeed after factoring out $X^2$ the series is bounded by
$\sum_{s\ge0}X^s/s!$. For $l\ge(128/3)X_0(1+X_0)e^{X_0}$ the
error is at most $3X/(256(1+X))$, at most three quarters of the
gap in \eqref{eq:scalar} even as $X$ tends to zero. This proves
\eqref{eq:low}.
\end{proof}

\begin{lemma}\label{lem:moment}
For the kernel in \eqref{eq:U},
\begin{equation}\label{eq:double}
 Q_i:=\sum_{r=0}^i U_{ir}
 =\frac{(n+i)!!\,(n-i-1)!!}{n!!\,(n-1)!!}\asymp e^{A_i}.
\end{equation}
For the weights of any unit product $\Phi=\psi\otimes\psi$ one has
\begin{align}
 \sum_{i^2>n}w_i(1+A_i)^{-4} e^{A_i}&\lesssim1,\label{eq:neg}\\
 \sum_{i^2>n}w_i(1+A_i)^{-1/4} e^{(1-\eta/2)A_i}
 &\lesssim\eta^{-3/4}\qquad(0<\eta\le1).\label{eq:eta}
\end{align}
\end{lemma}
\begin{proof}
The beta integral and \eqref{eq:legendre} give
\[
 Q_i=(n+1)\int_0^1 x^n L_i(1/x)\,dx .
\]
Indeed the $r$th term uses $(1-x)^r/(2x)^r$ and
$(n+1)\int_0^1 x^{n-r}(1-x)^r\,dx=1/\binom nr$.
For $i+2\le n$ differentiate
$x^{n+1}(L_{i+2}(1/x)-L_i(1/x))$. The identities
\[
 L'_{i+2}-L'_i=(2i+3)L_{i+1},\qquad
 (2i+3)y L_{i+1}(y)=(i+2)L_{i+2}(y)+(i+1)L_i(y)
\]
follow by differentiation of the generating function.
Both boundary terms vanish, giving
$(n-i-1)Q_{i+2}=(n+i+2)Q_i$. The initial values $Q_0=1$,
$Q_1=(n+1)/n$ give \eqref{eq:double} with $(-1)!!=0!!=1$.
For the comparison, Stirling's formula yields
\[
 h!!\asymp\sqrt{1+h}(h/e)^{h/2},\qquad
 (h-1)!!\asymp(h/e)^{h/2}\qquad(h\ge0),
\]
with $0^0=1$. The remaining factor
$\sqrt{(1+n+i)/(1+n)}$ is bounded above and below, including at
$i=n$.

When $i^2>n$, $U_{i1}=\lambda_i/(2n)\ge1/2$, so
$Q_i-1\ge Q_i/3$. The probability law proportional to $U_{ir}$ on
$1\le r\le i$ has mean at most $12A_i$. For $i\le n/2$ sum
\[
 (r+1)U_{i,r+1}
 =\frac{(i-r)(i+r+1)}{2(n-r)}U_{ir}
 \le (2i^2/n)U_{ir}\qquad (0\le r<i)
\]
and allow a factor three for deleting zero. For $i>n/2$ use
$r\le i\le 2i^2/n$. By Markov's inequality,
\begin{equation}\label{eq:mass}
 \sum_{1\le r\le24 A_i}U_{ir}\ge Q_i/6\qquad(i^2>n),
\end{equation}
with out-of-range entries zero.

We next have $0\le W_r(\Phi)\lesssim1$ for $0\le r\le n$.
In the alternating expression following \eqref{eq:U}, drop the signs
and compare $\Bin(r,1/2)$ pointwise with $\Bin(n,r/(2n))$.
For $0<r<n$ the ratio of the two masses at $j$ is maximal at
$\lceil r/2\rceil$, since the sign of its successive change is the
sign of $(n-r)(r-2j)$ for $j<r$. There the numerator is
$O(r^{-1/2})$ and the denominator is $\gtrsim r^{-1/2}$ by Stirling,
as the distance from the mean is at most $1/2$ and the variance is
between $r/4$ and $r/2$. At $r=0,n$ the laws coincide. The comparison
gives $W_r(\Phi)\lesssim F(r/(2n))\le1$.

Finally weight \eqref{eq:mass} by $(1+r)^{-4}$ inside the sum,
use \eqref{eq:double} and average over $i$ to obtain
\eqref{eq:neg} from $\sum_{r\ge1}(1+r)^{-4}W_r(\Phi)\lesssim1$.
With weights $(1+r)^{-1/4}e^{-\eta r/48}$ the same argument gives
\eqref{eq:eta}, since on this range the exponential is at least
$e^{-\eta A_i/2}$ and
$\sum_{r\ge1}(1+r)^{-1/4}e^{-\eta r/48}\lesssim\eta^{-3/4}$
by integral comparison.
\end{proof}

\section{Averages over nearby cuts}\label{sec:hyper}

Take $n<N\le2n$ and $\eta=1-n/N$. Increasing the Bernstein degree
in \eqref{eq:F} from $n$ to $N$ multiplies the first expansion by
$(t+(1-t))^{N-n}$. The new coefficient of index $l$ therefore satisfies
\begin{equation}\label{eq:hyper}
 \E f_J=\sum_i w_i R_i(N,l),\qquad
 \Prob(J=j)=\frac{\binom nj\binom{N-n}{l-j}}{\binom Nl}.
\end{equation}
This is the number of original positions in a uniform $l$-subset of
$N$ positions of which $n$ are original. Increasing the degree is
purely a polynomial operation, with no assumption on $\dim H$.

\begin{lemma}\label{lem:elevated}
For all sufficiently large $l\le N/2$ with $l\eta^3\ge1$, the law in
\eqref{eq:hyper} satisfies
\begin{equation}\label{eq:elevated}
 \E f_J\le1-D(l/N)/4+O((l\eta^3)^{-1/4}).
\end{equation}
\end{lemma}
\begin{proof}
For $i^2>N$ we claim
\[
 |R_i(N,l)|\lesssim l^{-1/4}(1+A_i)^{-1/4} e^{(1-\eta/2)A_i}.
\]
Indeed $B_i\le(1-\eta)A_i$. If $i/N\le\sigma/2$, then
$i\sigma\ge\sqrt{l A_i}/2$ by $n/N\ge1/2$ and \eqref{eq:phi}.
Use \eqref{eq:fine} and $A_i\ge1/2$. Otherwise
$A_i\ge i^2/(2n)\ge l/16$, so \eqref{eq:rough} suffices because
\[
 l^{3/4}(1+A_i)^{1/4}e^{-\eta A_i/2}\lesssim1 .
\]
Here $\eta\ge l^{-1/3}\ge(16A_i)^{-1/3}$, so the exponential absorbs
the powers. By \eqref{eq:eta} the whole contribution from $i^2>N$
is $O(l^{-1/4}\eta^{-3/4})$ in absolute value. For $i^2\le N$ apply
\eqref{eq:low} and extend the sum of its majorant to all $i$, since
$1-(1-L_i(1-2t))/4\ge1/2$. This gives \eqref{eq:elevated}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:average}]
Take an even integer $s$ nearest to $a n k^{-1/3}$ and put $N=n+s$.
Choose $l$ by randomizing between the floor and ceiling of $kN/n$
with mean $kN/n$, taking that value if it is integral. Both choices
satisfy $l\le N/2$. Indeed if $N$ is even this is immediate, and
if $N$ is odd then $n$ is odd and $N/2-kN/n\ge N/(2n)>1/2$.
Conditionally on $l$ take the law \eqref{eq:hyper}. Its conditional
mean and variance are
\[
 l n/N,\qquad l(n/N)(1-n/N)(N-l)/(N-1)
\]
by counting single positions and pairs. The means differ by at most
one. Thus $\E J=k$, and
$\Var(J)\le k\eta+1\le4a k^{2/3}$ for large $k$.

For fixed $a$, uniformly in $n\ge2k$, we have $N\le2n$ eventually,
$nl/N=k+O(1)$, and
\[
 l\eta^3=(kN/n+O(1))(s/N)^3
        =(1+o(1))a^3 .
\]
In particular $l\eta^3\ge a^3/2$ for sufficiently large $k$ in
terms of $a$. This follows directly from $|s-a n k^{-1/3}|\le1$.
Apply \eqref{eq:elevated} and \eqref{eq:gap} for both roundings to get
\eqref{eq:mean} with an absolute $C_1$.

For \eqref{eq:window} take $a=4$. If $B_{m,t}(j)$ denotes a binomial
mass, then for $t=l/N$ the conditional mass is
\[
 \Prob(J=j\mid l)=
 \frac{B_{n,t}(j)\,B_{s,t}(l-j)}{B_{N,t}(l)} .
\]
When $|j-k|\le k^{1/3}$ both numerator arguments are within
$k^{1/3}+1$ of their means. The means are of orders $k,k^{2/3}$
respectively and $t\le1/2$. Thus the two masses are
$\gtrsim k^{-1/2}$ and $\gtrsim k^{-1/3}$. Indeed for $m$ trials,
$\mu=mt\to\infty$ and $|j-\mu|\le C\sqrt\mu$, Stirling's formula
gives a prefactor comparable to $\mu^{-1/2}$ and exponential cost
\[
 j\log(j/\mu)+(m-j)\log((m-j)/(m-\mu))=O_C(1).
\]
The cost and its first derivative vanish at $\mu$, and its second
derivative $1/j+1/(m-j)$ is $O(1/\mu)$ on the indicated interval for
large $\mu$. The denominator mass is $O(k^{-1/2})$. Each such $j$
therefore has probability $\gtrsim k^{-1/3}$. Now use $f_j\ge0$
and \eqref{eq:mean}. This also covers windows containing cuts larger
than $n/2$.
\end{proof}

\section{Transfer with few excitations}\label{sec:excitations}

For fixed cuts Goel \cite[Section 6.5, Lemma 6.5]{Goel} uses the
leading natural orbitals, splits the state by excitation count and
takes the filled determinant as the particle--hole vacuum. We use
this decomposition to obtain a transfer estimate uniform in the cut.

Let $\mu_1\ge\mu_2\ge\cdots$ be the eigenvalues of $\Gamma_1$,
extended by zeros. Choose $E$ spanned by the first $n$ eigenvectors,
and let $J_E$ count the particles outside $E$. Then
\begin{equation}\label{eq:holes}
 m(\psi):=\av{J_E}_\psi
 =\sum_{l>n}\mu_l=\sum_{l\le n}(1-\mu_l),\qquad
 m(\psi)\le\Delta\le2m(\psi).
\end{equation}
Indeed, in $\Delta=\sum_l\mu_l(1-\mu_l)$ use $\mu_l\ge\mu_n$ on
the first $n$ terms and $1-\mu_l\ge1-\mu_n$ on the rest for the
lower bound. For the upper bound replace these factors by one.

Fix $\eps=10^{-8}$ and write
\begin{equation}\label{eq:split}
 x=\one_{\{J_E\le\eps n\}}\psi,\qquad
 y=\psi-x,\qquad q=\norm y^2\le Z/\eps .
\end{equation}
The last estimate follows by Markov's inequality. Put
\[
 \Lambda=x\otimes x+x\otimes y+y\otimes x .
\]
We shall improve \eqref{eq:neg} for $\Lambda$ in two ways. There will
be a positive power of $1+A_i$ on the left and the bound will vanish
linearly in $Z$.

\begin{lemma}\label{lem:strong}
The vector $\Lambda$ satisfies
\begin{equation}\label{eq:strong}
 \sum_{i^2>n} w_i(\Lambda)(1+A_i)^6 e^{A_i}\lesssim Z .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Change of vacuum.}
Take the orbital basis adapted to $E$. Use annihilators $p_l=a_l$
outside $E$ and $h_l=a_l^\dagger$ inside $E$. Together they satisfy
the canonical anticommutation relations and annihilate the filled
determinant on $E$. Acting on it by products of the new creators gives
an orthonormal basis, so these variables again describe a fermionic
Fock space. A vector with $J_E=u$ and original particle number $n$
has $u$ outside particles and $u$ inside holes, hence $2u$ fermions
in the new variables. The transfer is
\[
 T=T_{\mathrm p}+T_{\mathrm h},\qquad T_{\mathrm p}=\sum_{l\notin E} p_l^\dagger\otimes p_l,\qquad
 T_{\mathrm h}=\sum_{l\in E}h_l\otimes h_l^\dagger ,
\]
where membership refers to the basis orbitals. The transfer of holes
has the reverse direction. Each part commutes with the other and
its adjoint, since interchanging modes gives a minus sign in both
copies.

\emph{Two fixed excitation counts.}
Take unit vectors $\xi,\zeta$ of counts $u,v$ respectively.
Here $P_s(\xi)$ and $P_s(\zeta)$ refer to the new particle numbers
$2u,2v$. With particles ordered before holes let $G^\xi_{jl}$ be
the block of the new $\Gamma_{j+l}(\xi)$ on index sets with $j$
particles and $l$ holes, and similarly for $\zeta$. For $a+b=r$,
Lemma~\ref{lem:order} gives the identity
\begin{align}
 &\norm{T_{\mathrm p}^{[a]}T_{\mathrm h}^{[b]}(\xi\otimes\zeta)}^2\notag\\
 &\qquad=\sum_{j=0}^a\sum_{l=0}^b(-1)^{j+l}
  \binom{v-j}{a-j}\binom{u-l}{b-l}
  \Tr(G^\xi_{jl}G^\zeta_{jl}).\label{eq:block}
\end{align}
To see the indices explicitly, multiply \eqref{eq:order} by the
corresponding formula for holes with the copies exchanged. For
residual particle sets $A,B$ and hole sets $C,D$ the first factor is
\[
 \av{p_B^\dagger p_A h_C^\dagger h_D}_\xi
 =\av{p_B^\dagger h_C^\dagger h_D p_A}_\xi
 =(G^\xi_{jl})_{(A,D),(B,C)} .
\]
The second factor has the indices reversed. This gives the trace
with each entry used once. The binomials count occupied subsets in
the two donor groups after the residual annihilations. The summation
over contracted sets in Lemma~\ref{lem:order} precedes any absolute
value estimate.

Cauchy--Schwarz bounds the trace by
$\sqrt{P_{j+l}(\xi)P_{j+l}(\zeta)}$. For every $M$-particle unit vector,
\begin{equation}\label{eq:trivial}
 P_s\lesssim \sqrt{s+1}\binom Ms .
\end{equation}
In fact retain just the $s$th summand in $F(s/M)\le1$ and use the
binomial mass at its mean, which by Stirling is
$\gtrsim(s+1)^{-1/2}$. Take $P_0=1$ for the vacuum and set
infeasible terms to zero. Combining \eqref{eq:block} and
\eqref{eq:trivial} and summing over $a+b=r$ gives
\begin{align}
 \sum_{a+b=r}\norm{T_{\mathrm p}^{[a]}T_{\mathrm h}^{[b]}(\xi\otimes\zeta)}^2
 &\lesssim (r+1)^2\,\mathcal B_r(u,v),\label{eq:convolve}\\
 \mathcal B_r(u,v)
 &:=\sum_{s=0}^r\binom{u+v}{r-s}
           \sqrt{\binom{2u}s\binom{2v}s}.\notag
\end{align}
Indeed for $s=j+l$ the sum of the contraction binomials over
$a-j,b-l$ is $\binom{u+v-s}{r-s}$ when feasible. Increase the top
to $u+v$ and allow $s+1$ splits of $s$ and a factor $\sqrt{s+1}$.

\emph{Exponential bounds for the convolution.}
Take $1\le r\le n$. If $u,v\le\eps n$, put $z=u+v$. Apply
$\binom wh/\binom nh\le(w/n)^h$ for $w\le n$ to the three binomials
in \eqref{eq:convolve}. Since $2\sqrt{uv}\le z$, Vandermonde's
identity gives
\[
 \mathcal B_r(u,v)\le (z/n)^r\binom{2n}r .
\]
For any integer $w\ge n$, the logarithm of
$\binom wr/\binom nr$ is convex in the integer $r$ from $0$ to $n$,
since $(w-r)/(n-r)$ increases. The endpoint chord for $w=2n$
gives $\binom{2n}r/\binom nr\le 4^r$. Therefore
\begin{equation}\label{eq:both}
 \frac{\mathcal B_r(u,v)}{2^r\binom nr}
 \le (2z/n)^r\lesssim (z/n)(3/4)^r .
\end{equation}

If only $\min(u,v)\le\eps n$, the other count is still at most $n$.
For $0\le j\le n$ the same chord argument gives
\[
 \binom{u+v}j\le B_\eps^j\binom nj,\qquad
 B_\eps=\left(\frac{e(1+\eps)}{\eps}\right)^\eps .
\]
Use $w=n+\lfloor\eps n\rfloor$ and
$\binom{n+h}h\le(e(n+h)/h)^h$ for $h>0$, since
$x\log(e(1+x)/x)$ is increasing. At $h=0$ the ratio is one.
The square root in \eqref{eq:convolve} is at most
$(2\sqrt\eps\,n)^s/s!$. Put $\tau=\eps^{1/4}$. The $s$th term
of $\mathcal B_r(u,v)$ divided by $\binom nr$, for $s>0$, is at most
\begin{align*}
 B_\eps^r\binom rs\frac{(2\sqrt\eps\,n)^s}{(n-r+1)\cdots(n-r+s)}
 &\le B_\eps^r\binom rs
       \left(\frac{2e\sqrt\eps\,n}{n-r+s}\right)^s\\
 &\le B_\eps^r\binom rs \tau^s e^{2\sqrt\eps\,r/\tau}.
\end{align*}
For the first bound on the product use
$s!\binom{n-r+s}s\ge((n-r+s)/e)^s$. For the second use
$n/(n-r+s)\le r/s$, equivalent to $(n-r)(r-s)\ge0$, and
$(e b/s)^s\le e^b$ for $b>0$. The last bound covers $s=0$ too.
Summing and dividing by $2^r$ gives
\begin{equation}\label{eq:one}
 \frac{\mathcal B_r(u,v)}{2^r\binom nr}
 \le\left(\frac{B_\eps(1+\tau)e^{2\sqrt\eps/\tau}}{2}\right)^r
 \le (3/4)^r ,
\end{equation}
since $\tau=1/100$ and the base is less than $0.52$. This estimate
includes $r=n$.

\emph{Recombining sectors.}
Since $T^{[r]}=\sum_{a+b=r}T_{\mathrm p}^{[a]}T_{\mathrm h}^{[b]}$, Cauchy--Schwarz
costs a factor $r+1$ in the squared norm. For fixed $a,b$ distinct
input pairs $(u,v)$ remain orthogonal, since their output outside
counts are $(u+a,v-a)$. Consequently \eqref{eq:convolve} can be
averaged with weights equal to the squared norms of the sector
components in the two factors. For $x\otimes x$ the extra factor
$(u+v)/n$ in \eqref{eq:both} averages to at most
$2\av{J_E}_\psi/n\le2Z$. For $x\otimes y$ and $y\otimes x$ use
\eqref{eq:one} and total weight at most $q$ for each. Bounding the
squared norm of a sum of three vectors by three times the sum of
their squared norms proves
\begin{equation}\label{eq:expdecay}
 W_r(\Lambda)\lesssim Z(r+1)^3(3/4)^r\qquad (1\le r\le n).
\end{equation}

Finally \eqref{eq:U} gives the recurrence
\[
 \lambda_i U_{ir}=r(r+1)U_{ir}+2(r+1)(n-r)U_{i,r+1}
\]
with the terminating term zero. Divide by $n$ and iterate six
times, summing over starting indices. Each step stays with factor
at most $2r$ or advances with factor at most $2(r+1)$. There are
at most $2^6$ paths to any final index $r$, each of weight at most
$(2r)^6$, and none of positive weight ending at zero. Hence
\[
 (\lambda_i/n)^6 Q_i\lesssim\sum_{r\ge1}r^6 U_{ir}.
\]
For $i^2>n$, $1+A_i\le2\lambda_i/n$ by \eqref{eq:phi}. Now
\eqref{eq:double} bounds the left side of \eqref{eq:strong} by a
constant times $\sum_{r\ge1}r^6 W_r(\Lambda)$. Apply
\eqref{eq:expdecay}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:point}]
When $q>0$ take $\chi=y/\sqrt q$, otherwise take any unit vector in
$\bigwedge^n H$. Write $\Xi=\chi\otimes\chi$, so that
$\Phi=\Lambda+q\Xi$. Use complementation for both pure states and
put $b=\min(j,n-j)$, $R_i=R_i(n,b)$. For $b$ sufficiently large
\eqref{eq:low} applies to $i^2\le n$. For $i^2>n$ we have
\begin{equation}\label{eq:high}
 |R_i|\lesssim b^{-1/4}(1+A_i)^{3/4}e^{A_i}.
\end{equation}
Indeed in \eqref{eq:fine} use $i\sigma\ge\sqrt{b/2}$.
When $i/n>\sigma/2$, use $A_i\ge b/16$ in \eqref{eq:rough}.

Extend the nonnegative majorant in \eqref{eq:low} to all indices,
as in Lemma~\ref{lem:elevated}. By \eqref{eq:F},
\[
 f_j(\psi)\le 1-D(b/n)/4+\sum_{i^2>n} R_i w_i(\Phi).
\]
In the last sum expand
\[
 w_i(\Phi)=w_i(\Lambda)
   +2q\operatorname{Re}\av{\Pi_i\Lambda,\Pi_i\Xi}
   +q^2 w_i(\Xi).
\]
The first term contributes $O(b^{-1/4}Z)$ by
\eqref{eq:high} and \eqref{eq:strong}. The cross term contributes
$O(b^{-1/4}q\sqrt Z)$ by weighted Cauchy--Schwarz, using
\eqref{eq:strong} for $\Lambda$ and \eqref{eq:neg} for $\Xi$.
Indeed the geometric mean of the two weights is $(1+A_i)e^{A_i}$,
which dominates the weight in \eqref{eq:high} after removal of
$b^{-1/4}$.

Keep the sign of $R_i$ for the last term. Exactly,
\[
 \sum_{i^2>n}R_i w_i(\Xi)
 = f_j(\chi)-\sum_{i^2\le n}R_i w_i(\Xi)
 \le f_j(\chi)+O(1)
\]
by the bounded low coefficients. This sum is multiplied by
$q^2\le Z^2/\eps^2$. Since $q\sqrt Z\le Z/\eps$ and
$D(b/n)/4\ge Z/1280$, increasing the absolute threshold for $b$
absorbs the first two contributions at cost at most $Z/2560$.
This proves \eqref{eq:point}.
\end{proof}

\section{Three copies and the first nine cuts}\label{sec:table}

By pure-state complementation we may take $2\le k\le n/2$ in the
purity argument. Thus $k$ now denotes the smaller cut and $b$ will
serve as a summation index. Set
\[
 a=n-k,\qquad C=\binom nk,\qquad P=P_k=C^2\Tr\rho_k^2 .
\]
Our aim is $P\le C$. The reduction below gives a symmetric matrix
whose rows admit positive expansions. Symmetry permits us to compare
one coefficient of the last row to the sum of the coefficients of
the first row. We first prove the reduction for arbitrary $k$.

\subsection{The contraction matrix}
Use the ordered tensor entries of a unit vector $\psi$ in an
orthonormal orbital basis. Here a word runs over all ordered strings
of its length, and $\sum_I|\psi_I|^2=1$ for words of length $n$.
For $0\le c\le k$ set
\[
 F_c(I,J,L)=\sum_{A,B}\psi_{A I}\psi_{B J}\overline{\psi_{ABL}},
 \qquad (|A|,|B|,|I|,|J|,|L|)=(a,c,k,n-c,k-c).
\]
The groups $I,J$ are separately antisymmetric. Let $\mathsf S_b$
exchange $b$ slots of $I$ with $b$ slots of $J$ by disjoint transpositions, leaving $L$ fixed.
Its expectation is real and independent of the paired positions by
conjugation with permutations within each group. Put
\begin{equation}\label{eq:M}
 N_c=C^2\binom kc\binom nc,\qquad
 M_{cb}=N_c\binom kb\binom{n-c}b\av{F_c,\mathsf S_b F_c}
 \qquad(0\le c,b\le k).
\end{equation}

\begin{lemma}\label{lem:symmetric}
We have $M=M^{\mathsf T}$ and $M_{00}=P$.
\end{lemma}
\begin{proof}
For $c=0$ the $I,L$ indices give the matrix $\rho_k$ and the $J$
indices give $\psi$. This proves the formula for $M_{00}$.
For symmetry put $I=XY$, $J=ZW$ with $|Y|=|Z|=b$. Before scaling,
the summands are
\[
 \psi_{AXY}\psi_{BZW}\overline{\psi_{ABL}}\,
 \overline{\psi_{A'XZ}}\overline{\psi_{B'YW}}\psi_{A'B'L}.
\]
Equivalently concatenate the rows for the three unconjugated factors
and the columns for the three conjugated factors in the array
\[
 \begin{pmatrix}
 X&Y&A\\ Z&W&B\\ A'&B'&L
 \end{pmatrix},
 \qquad (d_{rs})=
 \begin{pmatrix}
 k-b&b&a\\ b&n-b-c&c\\ a&c&k-c
 \end{pmatrix},
\]
where $d_{rs}$ are the lengths. Moving $A,B$ to the ends of the
first two rows and $A',B'$ to the ends of the first two columns
costs the sign $(-1)^{ak+c(n-c)}$ twice. Reverse the order of rows
and of columns simultaneously. This interchanges $b,c$ in the length
array. Within the rows the sign exponent is
$\sum_r\sum_{s<t}d_{rs}d_{rt}$, and within the columns it is the
same since $d_{rs}=d_{sr}$. Thus there is no net sign.
The nine words are independent summation variables and the multiplier
in \eqref{eq:M} is $(n!)^3/\prod_{r,s} d_{rs}!$. It too is unchanged.
\end{proof}

\subsection{The subset graph}
Define
\begin{equation}\label{eq:V}
 V_{ci}(b)=[z^b](1+z)^{k-i}
    \sum_{r=0}^i\binom ir\binom{a-c+i}r(-z)^r
 \qquad(0\le b,c,i\le k).
\end{equation}
In particular $V_{ci}(0)=1$.

\begin{lemma}\label{lem:positive}
There are real numbers $u_{ci}$ satisfying
\begin{equation}\label{eq:positive}
 M_{cb}=\sum_{i=0}^k u_{ci}V_{ci}(b),\qquad
 u_{ci}\ge0,\qquad u_{kk}\ge P^2/C .
\end{equation}
\end{lemma}
\begin{proof}
Fix $c$ and put $m=n-c\ge k$. Let $\Omega$ consist of the $k$-subsets
of the $k+m$ positions in the first two groups. For $D\in\Omega$
choose a permutation $\pi_D$ carrying the first $k$ positions onto
$D$. Then
$v_D=\sgn(\pi_D)\pi_D F_c$ is well defined by the separate
antisymmetries. The real Gram matrix
$G_{DE}=N_c\operatorname{Re}\av{v_D,v_E}$ is positive semidefinite.
A common permutation acts by a common signed isometry, so the entry
depends only on $b=|D\setminus E|$. Choosing a representative with
$b$ transpositions gives $N_c(-1)^b\av{F_c,\mathsf S_b F_c}$.

We recall the eigenvalue calculation for the Johnson scheme.
Let $A_b$ indicate pairs at distance $b$ on $\Omega$.
For $0\le j\le k$ choose $j$ disjoint pairs $x_l,y_l$ of positions.
The nonzero function
\[
 D\longmapsto\prod_{l=1}^j
    (\one_{\{x_l\in D\}}-\one_{\{y_l\in D\}})
\]
is an eigenvector of every $A_b$ with eigenvalue
\[
 E_j(b)=\sum_t(-1)^t\binom jt\binom{k-j}{b-t}\binom{m-j}{b-t}.
\]
If a pair is unseparated in $D$, swapping it cancels the neighbor
sum. Otherwise a contributing neighbor flips $t$ pairs and exchanges
$b-t$ of the remaining positions with $b-t$ positions outside.
This gives the formula. In particular $E_j(1)=(k-j)(m-j)-j$ are
distinct. The permutation-invariant matrices form the span of
$A_0,\ldots,A_k$ since distance classes are the orbits on ordered
pairs. The first $k+1$ powers of $A_1$ starting with the identity
belong to this space and are independent by the distinct eigenvalues.
Thus they span it, $A_1$ has precisely these $k+1$ eigenvalues, and
$A_b$ acts by $E_j(b)$ on the whole corresponding eigenspace.

Write $\mathsf{Q}_j$ for the orthogonal projections onto those eigenspaces.
Each vertex has $\binom kb\binom mb$ neighbors at distance $b$, so
\[
 (-1)^b M_{cb}=\frac{\Tr(G A_b)}{|\Omega|}
   =\sum_{j=0}^k\frac{\Tr(G \mathsf{Q}_j)}{|\Omega|}E_j(b).
\]
Put $u_{c,k-j}=\Tr(G\mathsf{Q}_j)/|\Omega|\ge0$. Setting $r=b-t$ in the
eigenvalue sum gives $(-1)^b E_{k-i}(b)=V_{ci}(b)$, as required.

For $c=k$ there are $n$ positions, $N_k=C^3$, and $\mathsf{Q}_0$ is the
projection onto constants since the subset graph is connected.
Averaging the $v_D$ over the subsets gives $\Alt_n F_k$, the
orthogonal antisymmetrization. Indeed the signed permutation of $F_k$
is constant on each coset of the subgroup preserving both groups.
It follows that
\[
 u_{kk}=C^3\norm{\Alt_n F_k}^2
 \ge C^3|\av{\psi,F_k}|^2=P^2/C .
\]
Indeed in
$\sum_{A,B,I,J}\overline{\psi_{IJ}}\psi_{A I}\psi_{B J}
\overline{\psi_{AB}}$
moving $A$ to the end in both occurrences costs the same sign twice
and leaves $\Tr\rho_k^2$.
\end{proof}

These statements hold in separable dimension. For example the map
forming $F_c$ contracts the $A,B$ indices of a tensor product against
the corresponding indices of a third tensor. As a Hilbert--Schmidt
matrix product its norm is at most the product of the three vector
norms by Cauchy--Schwarz. Thus finite-orbital truncation gives
convergence of $F_c$, of the finite Gram matrices and of all $u_{ci}$.

\subsection{The equality criterion}\label{sub:criterion}
It remains to show $u_{kk}\le P$. Then $P^2/C\le P$, and $P=C$
forces $u_{kk}=P$. In both constructions below this will imply
$u_{0i}=0$ for all $i>0$. We verify that this suffices for uniqueness.

As $V_{00}(1)=k$ and $\sum_i u_{0i}=P$, vanishing gives $M_{01}=kP$.
On the other hand the single swap on $F_0$ gives
\begin{equation}\label{eq:swap}
 M_{01}=C^2 k n\Tr(\Theta_1\rho_1),\qquad
 \Theta_1=\Tr_{2,\ldots,k}(\rho_k^2).
\end{equation}
Indeed tracing out $L$ from the vectorized $\rho_k$ leaves
$\rho_k^2$ on $I$, and the expectation of a swap on two product
factors is the trace of the product of the two single-slot reductions.
Hence $\Tr(\Theta_1(I-\Gamma_1))=0$. The positive operator $\Theta_1$ has
the same support as $\rho_1$. For any unit orbital $e$ put
$B_e=|e\rangle\langle e|\otimes I$ on the $k$ slots. Then
$\Tr(B_e\rho_k^2)=0$ if and only if $\Tr(B_e\rho_k)=0$, since
$\rho_k^2$ and $\rho_k$ have identical kernels. Positivity therefore
implies that $\Gamma_1$ is the identity on its support, so $Z=0$.

\subsection{Polynomial certificates for two through nine}\label{sub:cert}
Put $x=n-2k$. A certificate consists of a positive polynomial $d$
and a skew-symmetric polynomial matrix $L$ indexed by $0,\ldots,k$
such that for every integer $x\ge0$,
\begin{equation}\label{eq:cert}
 R_{ci}=d(\one_{\{c=0\}}-\one_{\{c=i=k\}})
       +\sum_{b=0}^k L_{cb} V_{ci}(b)\ge0,\qquad
 R_{0i}>0\quad(i>0).
\end{equation}
Indeed Lemmas~\ref{lem:symmetric} and \ref{lem:positive} give
\[
 0\le\sum_{c,i} R_{ci}u_{ci}
 =d(P-u_{kk})+\sum_{c,b} L_{cb}M_{cb}=d(P-u_{kk}) .
\]
Equality forces $u_{0i}=0$ for $i>0$, as required.

For $k=2$, take $d=2x+6$. Direct substitution into
\eqref{eq:V} and \eqref{eq:cert} gives
\[
 L=\begin{pmatrix}0&-x-2&-2\\x+2&0&1\\2&-1&0\end{pmatrix},
 \quad
 R=\begin{pmatrix}
 0&(x+4)^2&(x+2)(x+5)\\
 x+3&0&(x+2)(x+5)/2\\
 0&x+2&0
 \end{pmatrix}.
\]
This supplies the two-body input to Lemma~\ref{lem:gap}.

The ancillary files for this article are the eight certificates
\texttt{cut2.json} through \texttt{cut9.json} and the program
\texttt{verify.py}, all in \texttt{anc/}. Each certificate gives
$k$, the starting value $\texttt{start}=2k$, and an array
\texttt{pol} of coefficient lists in ascending powers of $x$.
The lists give $d$ followed by $L_{cb}$ for
$1\le c<b\le k$ in lexicographic order. Use skew symmetry, zeros on
the diagonal, and
\begin{equation}\label{eq:complete}
 L_{c0}=d\one_{\{c=k\}}-\sum_{b=1}^k L_{cb}V_{cc}(b),
 \qquad L_{0c}=-L_{c0}\qquad(1\le c\le k).
\end{equation}
For example at $k=3$ the four input rows, padded with zeros, are
\[
 \begin{array}{c|rrrr}
 &1&x&x^2&x^3\\ \hline
 d&1624391200&1587831600&422558400&33196902\\
 L_{12}&17209068&25856764&5532817&0\\
 L_{13}&62059400&37089488&0&0\\
 L_{23}&-87404440&-22131268&0&0
 \end{array}
\]

Here is the finite calculation proving \eqref{eq:cert} from the data.
Let $D$ be the longest input list length minus one. Each $V_{ci}(b)$
has degree at most $b$ by \eqref{eq:V}. Equation~\eqref{eq:complete}
raises the degree bound by at most $k$, and \eqref{eq:cert} by at
most another $k$. For every $g$ among $d$ and all the $R_{ci}$ form
its values at $0,\ldots,D+2k$ and repeatedly replace a row of values
by the differences of consecutive entries, later minus earlier.
The first entries of all rows are nonnegative, with the initial one
strictly positive for $d$ and the $R_{0i}$ with $i>0$. The degree
bounds for the calculation are
\[
 \begin{array}{c|rrrrrrrr}
 k&2&3&4&5&6&7&8&9\\ \hline
 D+2k&5&9&12&17&19&22&25&29 .
 \end{array}
\]
The command \texttt{python3 anc/verify.py} performs this calculation
with Python 3.8 or later, using only integer arithmetic and the
standard library. If $\delta g(x)=g(x+1)-g(x)$,
the first entries are $\delta^r g(0)$ and the polynomial identity
\[
 g(x)=\sum_{r=0}^{D+2k}\delta^r g(0)\binom xr
\]
follows from Pascal's rule. Each basis element is nonnegative at
every nonnegative integer, so the calculation covers all $n\ge2k$.

One can also dispense with differences. For all eight certificates,
expanding \eqref{eq:V}, \eqref{eq:complete} and \eqref{eq:cert}
in powers of $x$ gives nonnegative coefficients for $d$ and every
$R_{ci}$, with positive constant terms for $d$ and for $R_{0i}$
when $i>0$.

\section{A polynomial threshold for purity}\label{sec:interval}

We now prove $P\le C$ with uniqueness when $a=n-k\ge4096 k^5$ for
every $k\ge2$. No finite certificate is needed here. The idea is to
change the basis in which the symmetry of $M$ is expressed, then
write $u_{kk}-P$ as a weighted sum of differences over intervals
of indices. The weights will make every off-diagonal coefficient
negative.

\subsection{Binomial inversion}
Use indices from $0$ to $k$. Define
\[
 v_{ji}=\frac{u_{ji}}{\binom kj},\qquad
 D_q=\frac{\binom{a+q}q}{\binom kq},\qquad
 t_{jiq}=\binom iq\frac{\binom{a-j+i+q}q}{\binom{a+q}q},
 \qquad T_{jq}=\sum_i v_{ji}t_{jiq}.
\]
In this section $T$ denotes a scalar matrix. Since
$t_{jjq}=\binom jq$ and $t_{jiq}=0$ for $i<q$, we have
$T_{00}=P$ and $T_{kk}=u_{kk}$. We claim
\begin{equation}\label{eq:bin}
 \widehat M_{jb}:=\frac{M_{jb}}{\binom kj\binom kb}
 =\sum_{q=0}^b(-1)^q\binom bq D_q T_{jq}.
\end{equation}
In \eqref{eq:V} factor out $(1+z)^k$ and set $y=z/(1+z)$.
The coefficient of $y^q$ in the remaining polynomial is
\[
 (-1)^q\binom iq\sum_{l=0}^q\binom ql\binom{a-j+i}l
 =(-1)^q\binom iq\binom{a-j+i+q}q .
\]
Extracting $z^b$ gives the factor
$\binom{k-q}{b-q}/\binom kb=\binom bq/\binom kq$ after division
by $\binom kb$. This proves \eqref{eq:bin}.

The matrix $B$ with entries $B_{rq}=(-1)^q\binom rq$ satisfies
$B^2=I$ by the binomial theorem. Equation~\eqref{eq:bin} reads
$\widehat M=T\diag(D)B^{\mathsf T}$. Hence the symmetric matrix
$Y=B\widehat M B^{\mathsf T}$ satisfies
\[
 Y=BT\diag(D),\qquad Y_{rq}=D_q\sum_{j\le r}(-1)^j\binom rj T_{jq}.
\]
For $p<r$ invert the first index by writing
$D_p T_{rp}=\sum_{q\le r}(-1)^q\binom rq Y_{qp}$.
Replace $Y_{qp}$ by $Y_{pq}$ only for $q>p$. We get
\begin{align}
 \frac{T_{rp}}{\binom rp}-T_{pp}
  ={}&\sum_{j<p}(-1)^{p-j}\binom pj\frac{r-p}{r-j}T_{jp}\notag\\
   &+\sum_{j\le p}\sum_{q=p+1}^r(-1)^{q+j}
      \frac{\binom rq\binom pj}{\binom rp}\frac{D_q}{D_p}T_{jq}.
 \label{eq:invert}
\end{align}
For the first sum we used
\[
 \sum_{q=j}^p(-1)^{q+j}\binom rq\binom qj
 =(-1)^{p-j}\binom rj\binom{r-j-1}{p-j}
 =(-1)^{p-j}\binom rp\binom pj\frac{r-p}{r-j}.
\]
The term $j=p$ gives $T_{pp}$.

\subsection{Weights on intervals}
Write $W_s(t)=(t+1)\cdots(t+s)$ with $W_0(t)=1$.
For $1\le s$ and $2s\le r\le k$ set
\begin{equation}\label{eq:b}
 b_{s,r}=\frac12\left(\frac1{r-1}+\frac{s(2s-1)}{k-r+s}\right),
 \qquad \frac1{2k}\le b_{s,r}\le k .
\end{equation}
For $0\le p<r\le k$ put $d=r-p$, $s=\lfloor d/2\rfloor$.
Define weights $\omega_{pr}$ by
\begin{equation}\label{eq:weights}
 F_{pr}:=\frac{\omega_{pr}}{\binom rp}
   =\frac{W_s(k-r)}{r a^s}z_{pr},\qquad
 z_{pr}=
 \begin{cases}
  1 & d\ge3\text{ odd},\\
  b_{s,r}-p & d\text{ even}.
 \end{cases}
\end{equation}
Define the adjacent weights last by
\[
 \omega_{p,p+1}=z_{p,p+1}
  =1-\sum_{\substack{u\le p<v\\v-u\ge2}}\omega_{uv}.
\]
The weights may have either sign. Their sum over intervals crossing
each gap is one. Hence for any sequence $X$,
\[
 \sum_{p<r}\omega_{pr}(X_r-X_p)=X_k-X_0 .
\]
Take $X_r=T_{rr}$. In each difference insert
$T_{rp}/\binom rp$ and apply \eqref{eq:invert} to the second part.
After collecting coefficients we get
\begin{equation}\label{eq:telescope}
 u_{kk}-P=T_{kk}-T_{00}=\sum_{j,i} H_{ji}v_{ji},
\end{equation}
where
\begin{align}
 H_{ji}={}&\sum_{p<j}\omega_{pj}
              \left(t_{jij}-\frac{t_{jip}}{\binom jp}\right)\notag\\
 &+\sum_{j<p<r}\omega_{pr}(-1)^{p-j}
              \binom pj\frac{r-p}{r-j}\,t_{jip}\notag\\
 &+\sum_{j\le p<q\le r\le k}(-1)^{q+j}\binom rq\binom pj
               F_{pr}\frac{D_q}{D_p}\,t_{jiq}.
 \label{eq:H}
\end{align}
On the diagonal the first line vanishes by $t_{jjp}=\binom jp$
and the others by the upper index, so $H_{jj}=0$.

\begin{lemma}\label{lem:negative}
If $a\ge4096k^5$, then $H_{ji}<0$ for $i\ne j$. In addition
$-H_{0i}\ge a/(8k)$ for $i>0$.
\end{lemma}
\begin{proof}
Set $\delta=k^3/a\le1/(4096 k^2)\le1/16384$.
For $d\ge2$ in \eqref{eq:weights},
$|\omega_{pr}|\le\delta^s$. Indeed
$\binom rp/r=\binom{r-1}{d-1}/d\le k^{d-1}$,
$W_s(k-r)\le k^s$, and $|z_{pr}|\le k$ for even $d$ and is one
for odd $d$. At most $d$ intervals of length $d$ cross a given gap,
so
\[
 |z_{p,p+1}-1|\le\sum_{s\ge1}(4s+1)\delta^s\le6\delta .
\]
With the left endpoint fixed, or with the right endpoint fixed, the
sum of absolute weights is at most
$1+6\delta+2\delta/(1-\delta)<2$.

Throughout the calculation use
\begin{align}
 t_{jiq}&=\binom iq(1+\theta_1),&
 1+\theta_1&=\prod_{v=1}^q\left(1+\frac{i-j}{a+v}\right),\notag\\
 \frac{D_q}{D_p}&=a^{q-p}\frac{(k-q)!}{(k-p)!}(1+\theta_2),&
 1+\theta_2&=\prod_{v=p+1}^q(1+v/a)\quad(q>p).
 \label{eq:theta}
\end{align}
Each $|\theta_l|\le e^{k^2/a}-1\le2k^2/a$, and the product of
the two corrections differs from one by at most
$e^{2k^2/a}-1\le5k^2/a$. Including a further factor $z_{p,p+1}$
changes this bound to at most $12\delta$. We always have
$|z_{pr}|\le k$, and $|z_{pr}|\le2$ for odd gaps.

\smallskip
\noindent\emph{Below the diagonal, $i<j$.}
Only $-\sum_{p\le i} F_{pj}t_{jip}$ survives in \eqref{eq:H}.
Set $d=j-i$, $s=\lfloor d/2\rfloor$, and divide by
\[
 L^-=\frac{W_s(k-j)}{j a^s}.
\]
For $\alpha=i-p$ write $h=\lfloor(d+\alpha)/2\rfloor-s$.
The corresponding normalized term is
\[
 -a^{-h}\frac{W_{s+h}(k-j)}{W_s(k-j)}
        z_{pj}\binom i\alpha (1+\theta_1).
\]
For $h=0$ omit the corrections in \eqref{eq:theta} and replace any
adjacent $z$ by one. If $d$ is odd only $\alpha=0$ occurs, giving
$-1$. For $d=2s$ the terms $\alpha=0,1$ give
$-(b_{s,j}-i)-i=-b_{s,j}$, the second term being absent and zero
when $i=0$. The total error on these leading terms is at most
$24k\delta$.

When $h\ge1$ we have $\alpha\le2h+1$ and
$W_{s+h}(k-j)/W_s(k-j)\le k^h$. If $\alpha=2h+1$ then $d$ is
even and the gap $j-p$ is odd, so $|z_{pj}|\le2$. Otherwise
$\alpha\le2h$ and $|z_{pj}|\le k$. With
$\binom i\alpha\le k^\alpha$ this bounds each normalized term by
$4k\delta^h$. There are at most two terms per $h$. The total error
from the stated leading value is less than
$34k\delta<1/(4k)$.

\smallskip
\noindent\emph{Above the diagonal, $j<i$.}
Set $d=i-j$, $s=\lfloor d/2\rfloor$, $t=k-i$ and $w=d-s$.
This time divide by
\begin{equation}\label{eq:scale}
 L^+=\frac{a^w}{i}\frac{(t+s)!}{(k-j)!}
     =\frac{a^w}{i W_w(t+s)} .
\end{equation}
Before division the first line of \eqref{eq:H} has absolute value
at most $8\binom ij$. Indeed
$\binom ip/\binom jp=\binom ij/\binom{i-p}{j-p}\le\binom ij$,
and we have the bound two for the sum of absolute weights into $j$.
The second line is bounded by $4\binom ij 2^d$, using the same
bound out of each $p$, $(r-p)/(r-j)\le1$ and
$\binom pj\binom ip=\binom ij\binom d{p-j}$ for $p\le i$.
Together the two lines cost at most $12(2k)^d$. After division
use $1/L^+\le k(k/a)^w$ and $d\le2w$ to bound this by
$12k(4\delta)^w\le48k\delta$.

For each nonzero term of the third line put
\[
 \alpha=i-q,\quad \beta=p-j,\quad \gamma=r-q,\quad
 \tau=\alpha+\beta+\gamma,\quad l=\lfloor(r-p)/2\rfloor .
\]
All three indices are nonnegative,
$\alpha+\beta\le d-1$ and $\gamma\le t+\alpha$. Write
\[
 h=\alpha+\beta+l-s=\lfloor(d+\tau)/2\rfloor-s .
\]
Up to the factors $(1+\theta_1)(1+\theta_2)$ in \eqref{eq:theta},
the normalized term is
\begin{align}
 &(-1)^{q+j}a^{-h} z_{pr}\frac ir
       \binom i\alpha\binom p\beta\binom r\gamma\, R,\notag\\
 &\qquad R=\frac{(k-j)!}{(k-p)!}
   \frac{(t+\alpha)!}{(t+\alpha-\gamma)!}
   \frac{(t+s+h-\beta-\gamma)!}{(t+s)!}.
 \label{eq:term}
\end{align}
Indeed $r-p=d-\alpha-\beta+\gamma$,
$q-p-l-w=-h$, $k-r=t+\alpha-\gamma$ and
$k-r+l=t+s+h-\beta-\gamma$. Substitution in \eqref{eq:weights}
gives exactly the three factorial ratios.

For $h=0$ and odd $d$, only $\tau=0$ is possible, giving $-1$
before corrections. For $d=2s$ the four leading terms, with
adjacent $z$ replaced by one, are
\[
 \begin{array}{c|c|c}
  (\alpha,\beta,\gamma)&(p,q,r)&\text{contribution}\\ \hline
  (0,0,0)&(j,i,i)& b_{s,i}-j\\
  (1,0,0)&(j,i-1,i-1)&-i^2/(i-1)\\
  (0,1,0)&(j+1,i,i)&(j+1)(t+2s)/(t+s)\\
  (0,0,1)&(j,i,i+1)&it/(t+s)
 \end{array}
\]
The last row is absent when $i=k$ and its displayed value is then
zero. Since $i-j=2s$ and $i^2/(i-1)=i+1+1/(i-1)$, the sum is
\[
 b_{s,i}-\frac1{i-1}-\frac{s(2s-1)}{t+s}=-b_{s,i}.
\]
This cancellation explains the choice \eqref{eq:b}. Each contribution
has magnitude at most $2k$, so the leading error is at most
$96k\delta$.

For $h\ge1$ we bound the factorials in \eqref{eq:term}. Put
$A=t+s$ and $m=\beta+\gamma-h$. The first two ratios consist of
$\beta+\gamma$ falling factors in all, and the last ratio is
$(A-m)!/A!$. If $m\le0$, the combined product has $h$ factors
bounded by $k$ since $A-m=k-r+l\le k$. Thus $R\le k^h$, a case
which includes $A=0$.

If $m>0$, $A\ge m$ and the numerator has $h+m$ factors.
Each is at most $k$ and also at most $t+d\le2A+1\le3A$, since
$\alpha\le d-1$. Bound $h$ factors by $k$ and the remaining $m$
by $3A$. The denominator $m!\binom Am$ is at least $(A/3)^m$ by
$\binom Am\ge(A/m)^m$ and $m!\ge(m/e)^m$. Hence
\[
 R\le9^m k^h\le9^{h+1}k^h ,
\]
using $\tau\le2h+1$. When $h=1$ we can take $R\le8k$. Indeed
$m\le2$, and $m=1$ gives $3k$ by using the exact denominator $A$.
At $m=2$, $\beta+\gamma=3$ forces $\tau=3$ and $d$ even. Now
$t+d\le2A$ and $A\ge2$. After one factor is bounded by $k$ the
other two give a ratio at most $4A^2/(A(A-1))\le8$.

The three binomials in \eqref{eq:term} have product at most
$k^\tau/(\alpha!\beta!\gamma!)$, and $i/r\le1+\alpha$ since
$r\ge q\ge1$. When $\tau=2h+1$, $d$ is even and $r-p=d-\tau+2\gamma$
is odd. Thus in all cases $k^\tau |z_{pr}|\le2k^{2h+1}$.
For fixed $\tau$,
\[
 \sum_{\alpha+\beta+\gamma=\tau}
 \frac{1+\alpha}{\alpha!\beta!\gamma!}
 =\left(1+\frac{\tau}{3}\right)\frac{3^\tau}{\tau!}\le9
\]
by the multinomial identity and consecutive ratios. There are at
most two values of $\tau$ per $h$, and the two corrections together
have modulus at most two. Consequently the total absolute contribution
for $h=1$ is at most $72\cdot8 k\delta$, and for $h\ge2$ it is at most
\[
 72 k\sum_{h\ge2}9^{h+1}\delta^h
 =\frac{72\cdot9^3 k\delta^2}{1-9\delta}\le4k\delta .
\]
Including all three lines of \eqref{eq:H}, the error from the leading
value after division by $L^+$ is at most
\[
 (48+96+576+4) k\delta\le800 k^4/a<1/(4k).
\]
On either side of the diagonal the leading magnitude is at least
$1/(2k)$, proving strict negativity.

Finally take $j=0$. For $i=1$ the scale $L^+$ is $a/k$ and the
leading magnitude is one. For $i=2$ the scale is $a/(2k)$ and
$b_{1,2}\ge1/2$. For $i\ge3$ the scale is at least $(a/k)^2/k$
and the normalized magnitude is at least $1/(4k)$. These imply
$-H_{0i}\ge a/(8k)$ throughout.
\end{proof}

By \eqref{eq:telescope} and $v_{ji}\ge0$, Lemma~\ref{lem:negative}
proves $u_{kk}\le P$, with equality forcing $u_{0i}=0$ for $i>0$.
Together with Section~\ref{sub:criterion} this proves the remaining
purity and uniqueness statements in \eqref{eq:purity} for pure states.
Section~\ref{sub:limits} gives the mixed-state assertions.

\section{Fixed-cut stability}\label{sec:stability}

\begin{proof}[Proof of the stability assertion of Theorem~\ref{thm:purity}]
Fix $k\ge2$, write $n_*=k+4096k^5$ and first assume $n\ge n_*$. Put
\[
 p=P/C=f_k,\qquad \widetilde\rho_k=\rho_k^2/\Tr\rho_k^2,\qquad
 e=\Tr(\widetilde\rho_1(I-\Gamma_1)),
\]
where $\widetilde\rho_1=\Theta_1/\Tr\rho_k^2$ is the one-slot
reduction of $\widetilde\rho_k$ by \eqref{eq:swap}.
Since $V_{0i}(1)=k-i(a+i+1)$ by \eqref{eq:V}, the expansion
\eqref{eq:positive} gives
\[
 kPe=kP-M_{01}=\sum_i i(a+i+1)u_{0i}
 \le k(n+1)\sum_{i>0}u_{0i}.
\]
Since $v_{0i}=u_{0i}$, equations \eqref{eq:positive} and
\eqref{eq:telescope} and Lemma~\ref{lem:negative} yield
\[
 P(1-p)\ge P-u_{kk}\ge\frac{a}{8k}\sum_{i>0}u_{0i},
 \qquad e\le16k(1-p),
\]
where $n+1\le2a$.

Now impose $n\ge2n_*$. For $0<s<1$ let $E_s$ be the span of
orbitals with occupation $\mu_i>s$. Write $d_s=\dim E_s$ and
denote the projections onto $E_s$ and $\bigwedge^k E_s$ by
$\pi_s$ and $\Pi_s$, respectively. We claim that for $d_s\le n$
one has
\begin{equation}\label{eq:compress}
 \norm{\Pi_s\Gamma_k\Pi_s}_{\HS}^2\le\binom{n_s}k,\qquad n_s=\max(d_s,n_*).
\end{equation}

To prove this, expand the state in sectors of particle number $l$
inside $E_s$, with the inside orbitals ordered first. Within each
sector take the normalized state on the inside by tracing out the
outside. By \eqref{eq:entries} the compression $\Pi_s\Gamma_k\Pi_s$ is the average,
with the sector probabilities, of the unnormalized inside matrices
$\binom lk\rho_k^{(l)}$, set to zero for $l<k$. Indeed, products
with $k$ inside creators and $k$ inside annihilators preserve $l$
and have precisely these matrix elements in each sector.
Since $l\le d_s\le n_s$, we can adjoin $n_s-l$ orthogonal occupied
orbitals outside $E_s$, enlarging the space if necessary. The resulting
$n_s$-particle state has the same inside entries. As $n_s\ge n_*$,
apply the mixed-state purity bound from Section~\ref{sec:interval},
compress to $\bigwedge^k E_s$ and use convexity of squared
Hilbert--Schmidt norm.
This proves \eqref{eq:compress} without a stability assumption.

Write $e_s=\Tr(\widetilde\rho_1(I-\pi_s))$. Deleting rows and columns costs
\[
 P-\norm{\Pi_s\Gamma_k\Pi_s}_{\HS}^2
 \le 2\Tr((I-\Pi_s)\Gamma_k^2)\le2kP e_s ,
\]
where the last inequality bounds the projection onto at least one
outside slot by the sum of the individual outside projections.
For $d_s\le n$ we have $\binom{n_s}k/C\le n_s/n$ and
$1-n_s/n\ge(1-d_s/n)/2$ since $n_*\le n/2$. Hence
\[
 1-p+2kp e_s\ge\tfrac12(1-d_s/n)_+ .
\]
For $d_s>n$ this is automatic. Integrate over $0<s<1$.
The integral of $\pi_s$ is $\Gamma_1$ and that of $\min(d_s,n)$ is
$\sum_{i=1}^n\mu_i$. Hence by \eqref{eq:holes}
\[
 (1+32k^2)(1-p)\ge 1-p+2kp e
 \ge \frac{m(\psi)}{2n}\ge\frac{Z}{4}.
\]
Since $4+128k^2\le132k^2$, this proves \eqref{eq:fixedstab}.
The compressions have finite rank for $s>0$. Alternatively one
may pass to the limit by Section~\ref{sub:limits}. Complementation
gives the assertion at the other cut.
\end{proof}

In the notation of Goel \cite[Theorem 1.5]{Goel}, $D_k(\psi)=C-P$
and $m(\psi)$ is given by \eqref{eq:holes}. For a pure state,
\eqref{eq:fixedstab}, $\Delta\ge m(\psi)$ and
$C/n=\binom{n-1}{k-1}/k$ give
\[
 D_k(\psi)\ge\frac{1}{132k^3}\binom{n-1}{k-1}m(\psi)
 \qquad\bigl(n\ge2(k+4096k^5)\bigr).
\]
This answers the request for explicit constants in Goel's Question~7.1.
For every $k\ge2$ one may take, independently of the orbital dimension,
\[
 N_0(k)=2(k+4096k^5),\qquad c_k=\frac1{132k^3}.
\]
The factor two in $N_0(k)$ enters in the compression argument for
stability. The sharp bound $f_k\le1$ holds already for $n\ge k+4096k^5$.
These thresholds are sufficient and have not been optimized.

\section*{The remaining purity problem}
For large $k\le n/2$, \eqref{eq:window} gives the dimension-independent
bound $f_k\lesssim k^{1/3}$. One can also use \eqref{eq:point} to
localize a possible obstruction to $f_k\le1$. Fix $n,k$ in the range
of both estimates and take the supremum $f_k^*$ of $f_k$ over unit
vectors in all finite orbital dimensions. Thus $1\le f_k^*<\infty$.
If $Z\le c_0/(2C_4)$, then
\[
 f_k(\psi)-1\le -c_0Z+C_4 Z^2(1+f_k^*)
              \le C_4 Z^2(f_k^*-1)\le\tfrac12(f_k^*-1).
\]
Consequently if $f_k^*>1$, every maximizing sequence eventually has
$Z>c_0/(2C_4)$. For these states we can fix $a$ so that
$C_1a^{-3/4}<c_0/(2560 C_4)$. Then, once $k$ is sufficiently
large in terms of this $a$, \eqref{eq:mean} bounds the average
purity ratio strictly below one. To conclude the purity conjecture
by this route one would still need to control $f_k$ itself along
the maximizing sequence. In the entropy argument it is the concavity
step in \eqref{eq:curvature} that permits the passage to a single cut.

\end{document}